\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\definecolor{accent}{RGB}{151,57,19}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Local algebraic independence of q-zeta functions on the unit circle and radial orders at roots of unity},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the twenty-first paper in the series \emph{Complex Geometry of Integers}.}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\K}{\mathcal K}
\newcommand{\B}{\mathcal B}
\newcommand{\Y}{\mathbf Y}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[1]
\date{}
\title[Local independence and radial orders of $q$-zeta functions]{Local algebraic independence of $q$-zeta functions on the unit circle and radial orders at roots of unity}
\begin{document}
\begin{abstract}
Write $Z_s(q)=\sum_{n\ge1}\sigma_{s-1}(n)q^n$ and $D=q\,\dd/\dd q$.
At every point of the unit circle, $Z_2,Z_4,Z_6$ and all
$D^jZ_{2a+1}$, $a,j\ge0$, are algebraically independent over the
field of meromorphic germs at that point. Every rational expression
over $\C(q)$ genuinely involving these functions has the circle as
a natural boundary for meromorphic continuation. At a root of unity
$\lambda$ of order $c$, set $q=\lambda\exp(-4\pi^2z/c^2)$. Every
nonzero polynomial in the family with meromorphic germ coefficients
has a leading term $\exp(-m/z)z^\ell A(\log z)$ as $z\downarrow0$.
For the odd indices alone $m=0$. We describe the ideals of prescribed
minimum order $m$. The key is that changing the root of unity
multiplies each row of a Borel residue matrix by a common phase.
Modular inversion then gives the first surviving exponential.
\end{abstract}
\maketitle

\section{The local problem}\label{sec:intro}

For $|q|<1$ define
\begin{equation}\label{eq:z}
 Z_{w+1}(q)=\sum_{n\ge1}\sigma_w(n)q^n
   =\sum_{a,b\ge1}a^wq^{ab},\qquad
 \sigma_w(n)=\sum_{a\mid n}a^w,\qquad D=q\frac{\dd}{\dd q},
\end{equation}
where $w$ is a nonnegative integer. All fixed derivatives converge
normally on compact subdiscs. At a boundary point $\alpha$ let
$\K_\alpha$ denote the field of meromorphic germs in a full
neighbourhood of $\alpha$. A relation over this field means an
identity on the intersection of a sufficiently small neighbourhood
with the open unit disc.

\begin{theorem}\label{thm:main}
At every $|\alpha|=1$ the family
\begin{equation}\label{eq:family}
 Z_2,\quad Z_4,\quad Z_6,\qquad
 D^j Z_{2a+1}\quad(a,j\in\Z_{\ge0})
\end{equation}
is algebraically independent over $\K_\alpha$.
\end{theorem}
The assertion concerns every finite set of distinct labels. It
includes $Z_1$ and all its derivatives. The three even indices
occur at order zero. Their derivatives satisfy the Ramanujan
equations after an affine change of variables.

To state the radial result, write $\mathrm e(t)=\exp(2\pi\ii t)$.
Fix coprime integers $a,c$, $c\ge1$, choose $d$ with
$ad\equiv1\bmod c$, and set
\begin{equation}\label{eq:radial}
 \lambda=\mathrm e(a/c),\quad \omega=\mathrm e(-d/c),\quad
 \tau=\frac ac+\frac{2\pi\ii z}{c^2},\quad
 q=\lambda\exp(-4\pi^2z/c^2),\quad X=\e^{-1/z}.
\end{equation}

\begin{theorem}\label{thm:order}
Let $P$ be a nonzero polynomial over $\K_\lambda$ in the labelled
variables of \eqref{eq:family}, and denote its value along
\eqref{eq:radial} by $P^*(z)$. There are unique integers $m\ge0$,
$\ell\in\Z$ and a unique nonzero polynomial $A\in\C[u]$ such that
for some $b\ge0$,
\begin{equation}\label{eq:leading}
 P^*(z)=\e^{-m/z} z^\ell
 \left(A(\log z)+O\bigl(z(1+|\log z|)^b\bigr)\right)
 \qquad (z\downarrow0).
\end{equation}
If $P$ uses only odd indices, then $m=0$.
\end{theorem}

For instance, at $a=0,c=1$ modular inversion gives
\[
 \tau^4(1+240Z_4(q))-1=240X+O(X^2).
\]
The left side has zero asymptotic expansion in powers of $z$ and
$\log z$. Such cancellation is impossible for the odd part alone.
Corollary~\ref{cor:ideal} describes the condition $m\ge h$ by three
polynomial generators for each $h\ge1$.

In the upper half-plane the summand $u^w q^{uv}$ has phase
$\mathrm e(auv/c)$ along the vertical line $\Re\tau=a/c$.
For even $w$ the pairs $uv=n$ reappear after a Borel transform as a residue
at the integer $n$. The transformed phase is now $\omega^n$.
For instance, the divisors $1,2,3,6$ give $\sigma_0(6)=4$ and
$\sigma_2(6)=50$, so the residues for $w=0,2$ at $6$ are
$-2\omega^6$ and $-25\omega^6$. Changing the rational line
preserves their ratio. The same calculation at products of two
primes distinguishes all the columns needed in the proof.

\subsection*{Relation to previous work}
Zudilin \cite[Problem~2]{zudilin} asks for algebraic independence
over $\C(q)$ of the functions in \eqref{eq:family} with $j=0$.
We use the positive summation indices in \eqref{eq:z}, as in
B\'ezivin's formulation \cite{bezivin}. Pupyrev \cite{pupyrev}
proved linear independence and obtained partial algebraic
independence results. B\'ezivin treated a family with an auxiliary
parameter. Okounkov \cite[\S3.3]{okounkov} uses a different
normalization in a free generation question about odd indices and
their derivatives. We give the change of basis in
Section~\ref{sec:applications}.

There is substantial overlap with Helminen
\cite[Proposition~3.7, pp.~20~ff.]{helminen}. In his notation
$L_{2a}=Z_{2a+1}$. He states joint differential
algebraic independence over $\mathcal L_{\mathrm{DA}}$ of the
$L_{2a}$ with $a\ge0$, $a\ne1$, together with MacMahon's function
\[
 M(q)=\prod_{n\ge1}(1-q^n)^{-n},\qquad L_2=\frac{DM}{M},
\]
where $\mathcal L_{\mathrm{DA}}$ is his field of differentially
algebraic germs on a real tail. It contains the quasimodular forms
by \cite[Lemma~2.5]{helminen}. Replacing $M$ by $L_2$ in a
differentially independent family preserves differential independence.
Indeed, $D^j(DM/M)$ is $D^{j+1}M/M$ plus a rational function of
$M,\ldots,D^jM$, so the substitution is triangular after adjoining
$M$. His proof in fact establishes the result for all the $L_{2a}$
as an intermediate step. In the variable $v$ with $q=\e^{-1/v}$,
one has $D=v^2\partial_v$, which preserves the independence of
the full derivative family by triangularity. Together with the
classical independence of $E_2,E_4,E_6$ over $\C(q)$, this also
gives the mixed family over $\C(q)$. The fields $\K_\alpha$ allow arbitrary convergent Laurent
series at a boundary point, with no differential equation imposed
on the germs. Here we treat these local fields, the radial
orders at roots of unity and the resulting natural boundary.

The proof builds on two features of earlier work. The analysis of
Lambert series by Dorigoni and Kleinschmidt \cite[especially \S2.4]{dk} at roots of unity relates
factorial divergence to singularities of a Borel transform.
Hao \cite{hao} uses shifts of factorially normalized coefficients to
separate dilates of ordered divisor series near roots of unity. Here
different powers of a divisor occur at the \emph{same} singularities.
We distinguish their residues on products of two primes, a test
also used for ordinary Fourier coefficients by Xing
\cite[\S7, before Corollary~7.5]{xing}. The nonlinear step compares
the high coefficients of a polynomial with those of its partial
derivatives. The resulting nonvanishing statement survives the
logarithm in $Z_1$. It then detects the first nonzero Fourier
coefficient after inversion of the three even indices.

\section{The Mellin expansion and its residue matrix}\label{sec:mellin}

The coordinate in \eqref{eq:radial} identifies $\K_\lambda$ with
$\K=\C\{z\}[z^{-1}]\subset\C((z))$, where $\C\{z\}$ denotes
convergent power series at zero. Set $E=z\,\dd/\dd z$. In this
coordinate $D=-c^2(4\pi^2)^{-1}\partial_z$. For a formal series $G$
write $\B G(\xi)=\sum_{n\ge0}([z^n]G)\xi^n/n!$.

\begin{proposition}\label{prop:mellin}
Let $w\ge0$ be even. With $c_w=4(-1)^{w/2+1}/(2\pi)^{w+2}$,
along $z\downarrow0$ we have
\begin{equation}\label{eq:mellin}
 Z_{w+1}(q)\sim L_{w,a,c}(z,\log z)+c^{w+1}c_wz^{-w}G_{w,\omega}(z),
\end{equation}
where $L_{w,a,c}$ is a polynomial in $z^{-1},\log z$ and
$G_{w,\omega}\in z^{w+1}\C[[z]]$. The expansion admits any fixed
number of differentiations. Its formal tail has Borel transform
\begin{equation}\label{eq:H}
 \B G_{w,\omega}(\xi)=\frac12\sum_{n\ge1}\sigma_w(n)
 \left(\frac{\xi}{n}\right)^{w+1}
 \left(\frac{\omega^n}{n-\xi}+\frac{\omega^{-n}}{n+\xi}\right).
\end{equation}
This function is meromorphic on $\C$ with residues
$-\sigma_w(n)\omega^{\pm n}/2$ at $\pm n$.
\end{proposition}

\begin{proof}
Put $x=4\pi^2z/c^2$. Grouping both factors in \eqref{eq:z}
modulo $c$ gives the Dirichlet series for $\Re s>w+1$,
\[
 F(s)=c^{w-2s}\sum_{u,v=1}^c\mathrm e(auv/c)
             \zeta(s-w,u/c)\zeta(s,v/c),
\]
with $\zeta(s,t)$ the Hurwitz zeta function. For $\beta>w+1$
Mellin inversion and absolute convergence give
\[
 Z_{w+1}(q)=\frac1{2\pi\ii}
 \int_{\Re s=\beta}\Gamma(s)F(s)x^{-s}\,\dd s .
\]
The sum of the residues at the distinct points in $\{w+1,1,0\}$
defines $L_{w,a,c}$. The poles have order at most two. In
particular one retains the constant $F(0)$. For $a=0,c=1$,
$F(s)=\zeta(s-w)\zeta(s)$ and, with $\gamma$ Euler's constant,
\[
 L_{w,0,1}(z,\log z)=
 \begin{cases}
  (\gamma-\log x)/x+1/4,&w=0,\\
  w!\,\zeta(w+1)x^{-w-1}+\zeta(1-w)x^{-1},&w>0 .
 \end{cases}
\]
Indeed for $w=0$ the pole at one is double and
$\Gamma'(1)=-\gamma$. For positive even $w$, $\zeta(-w)=0$.

Shift to $\Re s=-N-1/2$ for any integer $N\ge1$.
Euler--Maclaurin summation for the finitely many Hurwitz parameters
gives polynomial growth on fixed vertical strips at large height
\cite[\S25.11]{dlmf}. Exponential decay in Stirling's formula
justifies the shift with remainder $O(z^{N+1/2})$. Inserting $(-s)^j$
gives the same estimate for $E^j$ of the remainder. Since
$\partial_z^j=z^{-j}\prod_{h=0}^{j-1}(E-h)$, the error for
$\partial_z^j$ is $O(z^{N+1/2-j})$, with all indices fixed.

For integers $R\ge1$ and $0<t\le1$ use the absolutely convergent
formula \cite[Equations 25.11.14 and 24.8.3]{dlmf}
\[
 \zeta(-R,t)=\frac{R!}{(2\pi\ii)^{R+1}}
       \sum_{j\in\Z\setminus\{0\}}\frac{\mathrm e(jt)}{j^{R+1}} .
\]
At $s=-r$, $r\ge1$, take $R=w+r,r$ in the two factors. The finite
sum for frequencies $j,k$ is
\[
 \sum_{u,v=1}^c\mathrm e((auv+ju+kv)/c)=c\,\omega^{jk}.
\]
Indeed the sum over $v$ selects $u\equiv-dk\bmod c$.
Group by $n=|jk|$. The two equal signs give $2\omega^n$ and
the two opposite signs give $2(-1)^{r+1}\omega^{-n}$.
The sum of $j^{-w-r-1}k^{-r-1}$ over positive factorizations
$jk=n$ is $\sigma_w(n)n^{-w-r-1}$. Since
$(-1)^r\ii^{-w-2r-2}=(-1)^{w/2+1}$, the residue including the
factor $(-1)^rx^r/r!$ is $c^{w+1}c_w z^r$ times
\begin{equation}\label{eq:G}
 [z^{w+r}]G_{w,\omega}
 =\frac{(w+r)!}{2}\sum_{n\ge1}\frac{\sigma_w(n)}{n^{w+r+1}}
       \bigl(\omega^n+(-1)^{r+1}\omega^{-n}\bigr).
\end{equation}
Here $c^{w+2r}$ from $F$, $c$ from the finite sum and $c^{-2r}$
from $x^r$ give $c^{w+1}$. Dividing by the factorial and summing
in $r$ yields \eqref{eq:H}. On compact sets the tail is dominated
by a constant times $\sum_n\sigma_0(n)n^{-2}=\zeta(2)^2$,
since $\sigma_w(n)\le n^w\sigma_0(n)$. Taking residues in the
$n$th summand proves the final assertion.
\end{proof}

For example, at $\lambda=1$ the terms of even degree in
\eqref{eq:G} vanish. At a primitive cube root with $a=1,c=3$
we have $\omega=\mathrm e(-1/3)$, and already the residue at $1$
changes from $-1/2$ to $-\omega/2$ for every $w$. The row at $3$
remains unchanged.

The shift
\begin{equation}\label{eq:T}
 T=z(E+1)=z^2\partial_z+z,\qquad \B(TG)=\xi\B G
\end{equation}
follows from $[z^m]TG=m[z^{m-1}]G$ for $m\ge1$. Hence
$-2$ times the residue of $\B(T^jG_{w,\omega})$ at $n>0$ is
$\omega^n n^j\sigma_w(n)$. The phase is common to the entire
row and nonzero, so it leaves the column rank unchanged.

\begin{lemma}\label{lem:rank}
Every finite set of distinct columns of
$\bigl(n^j\sigma_w(n)\bigr)_{n\ge1,\,(w,j)}$, $w,j\ge0$, is
linearly independent over $\C$.
\end{lemma}

\begin{proof}
Evaluate a relation with coefficients $b_{w,j}$ at $n=pr$ for
distinct primes $p,r$. Varying $p$ with $r$ fixed and then varying
$r$ gives the polynomial identity
\[
 \sum_{w,j} b_{w,j}(UV)^j(1+U^w)(1+V^w)=0.
\]
For $w>0$ the coefficient of $U^{j+w}V^j$ is exactly $b_{w,j}$.
The remaining terms are $4\sum_j b_{0,j}(UV)^j$. All coefficients
therefore vanish.
\end{proof}

\section{From simple poles to algebraic independence}\label{sec:large}

We give a coefficient criterion adapted to the two signs in
\eqref{eq:H}. It requires no estimates on the Borel transforms at
infinity.

\begin{lemma}\label{lem:borel}
Let $g_1,\ldots,g_d\in\C[[z]]$ have Borel transforms convergent
at the origin and meromorphic on $\C$, with at most simple poles
in $\{\pm1,\pm2,\ldots\}$ and no other singularities. If their
matrix of residues at these points has column rank $d$, then
$g_1,\ldots,g_d$ are algebraically independent over $\K$.
\end{lemma}

\begin{proof}
For $a\in\C^d$ write $g_a=\sum_i a_i g_i$. Let $V_0=\C^d$ and
let $V_r$ be the subspace on which both residues of $\B g_a$
at every pair $\pm s$, $1\le s\le r$, vanish. Since the intersection
is zero and the dimension is finite, $V_R=0$ for some $R$.
For each $1\le r\le R$ choose a complement of $V_r$ in $V_{r-1}$
and take its basis. The union gives a constant invertible change of
variables, with new series $f_i$. For each of these let $\rho_i$ be
the index $r$ of its complement. Its Borel transform is regular
inside $|\xi|<\rho_i$. At radius $\rho_i$ the pair of residues is
nonzero, and for a common radius the pairs are linearly independent.

Write $r_i^+$ and $r_i^-$ for these residues at $\rho_i$ and
$-\rho_i$. Subtract their two simple principal parts. Cauchy's
estimate on any circle of radius strictly between $\rho_i$ and
$\rho_i+1$ gives
\begin{equation}\label{eq:large}
 [z^n]f_i=n!\rho_i^{-n}
 \bigl(A_i+(-1)^nB_i+O(\theta_i^n)\bigr),\qquad
 A_i=-r_i^+/\rho_i,\quad B_i=r_i^-/\rho_i ,
\end{equation}
where $0<\theta_i<1$. In particular the columns $(A_i,B_i)^{\mathsf t}$
are independent within each radius.

Suppose a nonzero polynomial $P(\mathbf F)$ over $\K$ of least
total degree satisfies $P(\mathbf f)=0$. Multiply it by a power
of $z$ so that the coefficients are convergent power series. Retain
only the variables actually used. For each of them,
\[
 P_i=(\partial_{F_i}P)(\mathbf f)\in\C[[z]]\setminus\{0\}
\]
by characteristic zero and minimality. Set
\[
 \rho=\min_i\rho_i,\qquad I=\{i:\rho_i=\rho\},
 \qquad k=\min_{i\in I}\ord_z P_i .
\]
Count the analytic coefficient of each monomial as one factor and
let $b$ bound the number of factors, with repetitions. Fix an
integer $K>b+k+1$.

We claim that
\begin{equation}\label{eq:single}
 [z^n]P(\mathbf f)=
 \sum_{i\in I}\sum_{\ell=0}^{K-1}
 ([z^\ell]P_i)([z^{n-\ell}]f_i)
 +o\bigl((n-k)!\rho^{-(n-k)}\bigr).
\end{equation}
Every factor has its degree-$m$ coefficient bounded by
$C m!\rho^{-m}$, by \eqref{eq:large} or convergence. In a product
contributing to degree $n>2K$, first suppose all degrees are at most
$n-K$. The product of the corresponding factorials is at most
$(n-K)!K!$. Indeed, transferring a unit from a smaller positive
degree to a larger one increases the product until one degree reaches
the cap, and the remaining degrees have sum $K$. There are at most
$(n+1)^b$ choices of degrees. The resulting bound, divided by
$(n-k)!\rho^{-(n-k)}$, is $O_K(n^{b+k-K})=o(1)$.

Otherwise exactly one factor has degree $n-\ell>n-K$. With $\ell<K$
fixed, an analytic factor in this position contributes negligibly
by its exponential coefficient bound. A factor $f_i$ with
$\rho_i>\rho$ contributes negligibly by the strict ratio
$\rho/\rho_i<1$. More explicitly, after normalization the
two bounds for fixed $\ell$ are $O((M\rho)^n/(n-k)!)$ for some
$M>0$ and $O(n^{k-\ell}(\rho/\rho_i)^n)$, respectively.
For $i\in I$, choosing the occurrence of $f_i$
in that position and summing the remaining factors gives precisely
$[z^\ell]P_i$, including the multiplicity of repeated occurrences.
This proves \eqref{eq:single}.

Divide \eqref{eq:single} by $(n-k)!\rho^{-(n-k)}$. Terms with
$\ell<k$ vanish and terms with $\ell>k$ tend to zero. The left
side is zero. Along the even and odd subsequences, respectively,
\eqref{eq:large} gives
\[
 \sum_{i\in I}([z^k]P_i)\bigl(A_i\pm(-1)^k B_i\bigr)=0 .
\]
Independence of the pairs forces every $[z^k]P_i$, $i\in I$, to
vanish. This contradicts the definition of $k$.
\end{proof}

\section{Nonvanishing for the odd indices}\label{sec:odd}

\begin{proposition}\label{prop:odd}
For any nonzero polynomial over $\K_\lambda$ in finitely many of the
$D^jZ_{w+1}$ with $w\ge0$ even, \eqref{eq:leading} holds with
$m=0$.
\end{proposition}

\begin{proof}
For each $w$ in the polynomial, include all orders between zero
and its largest order $J_w$. By \eqref{eq:H}, \eqref{eq:T}
and Lemma~\ref{lem:rank}, the Borel transforms of the formal series
\[
 T^j G_{w,\omega},\qquad 0\le j\le J_w ,
\]
have a residue matrix of full column rank already at the positive
integers. Lemma~\ref{lem:borel} applies. The operator $T^j$ has
highest derivative term $z^{2j}\partial_z^j$, so this family and
the corresponding $\partial_z^jG_{w,\omega}$ are related by an invertible
triangular matrix over $\K$. The latter family is thus algebraically
independent over $\K$.

Introduce an indeterminate $u$ with $\partial_z u=1/z$. Write $L_{w,a,c}(z,u)$ for the polynomial in \eqref{eq:mellin} with $\log z$ replaced by $u$. Write $Y_{w,j}$
for the letter representing $D^jZ_{w+1}$ and $V_{w,j}$ for the
one representing $\partial_z^j G_{w,\omega}$. The substitution
\begin{equation}\label{eq:substitution}
 Y_{w,j}\longmapsto
 (-c^2/(4\pi^2))^j\left(
 \partial_z^j L_{w,a,c}(z,u)+
 c^{w+1}c_w\sum_{r=0}^j\binom jr
 (\partial_z^{j-r} z^{-w})V_{w,r}\right)
\end{equation}
is affine triangular over $\K[u]$. Its diagonal entries are
$(-c^2/(4\pi^2))^jc^{w+1}c_wz^{-w}\in\K^\times$, so it is invertible. The
image of a nonzero polynomial is therefore nonzero. At least one
coefficient of a power of $u$ is a nonzero polynomial in the $V_{w,j}$
over $\K$. By the preceding independence it remains nonzero on
substituting the formal derivatives. The result in $\C((z))[u]$
has a lowest power $z^\ell$ with coefficient $A(u)\ne0$.

We now evaluate the original polynomial on the functions. All factors,
including the germs, have expansions with a finite lower bound on
their powers of $z$. The logarithmic degrees in the product are
bounded. To compute through degree $\ell$, truncate each factor far
enough that its remainder times the allowed lowest powers of the
other factors is $O(z^{\ell+1}(1+|\log z|)^b)$ for a fixed $b$.
The derivative estimates of Proposition~\ref{prop:mellin} allow such
truncations for every factor. Expanding each finite product now gives
\[
 P^*(z)=z^\ell\left(A(\log z)+O\bigl(z(1+|\log z|)^b\bigr)\right).
\]
In particular no nonzero polynomial of this kind is flat, where
flatness means $O(z^N)$ for every positive integer $N$.
\end{proof}

\section{Modular inversion and exponential orders}\label{sec:modular}

Use the following Fourier series in a variable $Q$:
\[
 \mathcal E_2(Q)=1-24Z_2(Q),\qquad
 \mathcal E_4(Q)=1+240Z_4(Q),\qquad
 \mathcal E_6(Q)=1-504Z_6(Q).
\]
Write $E_k(\tau)=\mathcal E_k(\e^{2\pi\ii\tau})$. We use the
classical laws for $\gamma\in\mathrm{SL}_2(\Z)$ with bottom row $(r,t)$ and $v=r\tau+t$ \cite{zagier},
\begin{equation}\label{eq:transformation}
 E_2(\gamma\tau)=v^2 E_2(\tau)+\frac{6rv}{\pi\ii},
 \qquad E_k(\gamma\tau)=v^k E_k(\tau)\quad(k=4,6).
\end{equation}

\begin{lemma}\label{lem:modular}
The three series $\mathcal E_2,\mathcal E_4,\mathcal E_6$ in
$\C[[Q]]$ are algebraically independent over $\C$.
\end{lemma}

\begin{proof}
A polynomial relation over $\C$ would hold throughout the upper
half-plane by convergence. For fixed $\tau$, \eqref{eq:transformation}
would give
\[
 F\left(v^2E_2(\tau)+6rv/(\pi\ii),\
       v^4E_4(\tau),\ v^6E_6(\tau)\right)=0
\]
for every primitive bottom row. For each positive integer $r$ there
are infinitely many admissible $t$, hence infinitely many $v$.
Varying $r$ shows that this is an identity in independent variables
$r,v$. For $v\ne0$ the first argument runs over $\C$ as $r$ varies.
Thus each coefficient of $F$ in its first argument vanishes at
$(v^4E_4(\tau),v^6E_6(\tau))$. Separating powers of $v$ reduces the
claim to a relation between $E_4^aE_6^b$ of one weight $4a+6b$.

Near $Q=0$ both series are units. After dividing by one monomial,
the relation is a Laurent polynomial in $E_4^3/E_6^2$ with distinct
exponents, since $4(a-a')+6(b-b')=0$ forces
$(a-a',b-b')\in\Z(3,-2)$. The ratio starts with $1+1728Q+O(Q^2)$.
It assumes infinitely many values, so each coefficient vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Use $\Y$ as indeterminates for the odd variables and $U_k$ for
$E_k(\tau)$, $k=2,4,6$. Passing from the three even $Z_k$ to $U_k$
is an invertible affine change over $\C$. Using \eqref{eq:radial}, set
\[
 \gamma=\begin{pmatrix}-d&(ad-1)/c\\c&-a\end{pmatrix},
 \quad v=c\tau-a,\qquad
 \gamma\tau=-d/c-1/(cv).
\]
Then $\mathrm e(\gamma\tau)=\omega X$. Make the invertible
change over $\K$ given by
\begin{equation}\label{eq:W}
 W_2=v^2U_2+12z-1,\qquad W_4=v^4U_4-1,\qquad W_6=v^6U_6-1.
\end{equation}
By \eqref{eq:transformation} the values of these variables are
$W_k=\Phi_k(\omega X)$, where $\Phi_k(Q)=\mathcal E_k(Q)-1$.
Indeed $6cv/(\pi\ii)=12z$.

Express the polynomial in $\K[\Y,W_2,W_4,W_6]$ and substitute
the three series $\Phi_k(\omega X)$, keeping $X$ independent of $z$ for
the moment. The result is
\begin{equation}\label{eq:coeffs}
 \sum_{n\ge0}X^n P_n(z,\Y),\qquad P_n\in\K[\Y].
\end{equation}
It is nonzero. To see this, choose a nonzero coefficient of a
monomial in $\Y$ before substitution. It is a finite combination of
distinct monomials in the $W_k$ with coefficients in $\K$.
By Lemma~\ref{lem:modular} the corresponding products of $\Phi_k$
are linearly independent over $\C$, since replacing $X$ by
$\omega X$ is an automorphism of $\C[[X]]$. Their Taylor coefficient matrix
has a finite square minor of full column rank, since the kernels
of its successive row truncations form a decreasing sequence of
subspaces of a finite-dimensional space with zero intersection.
The same minor is invertible over $\K$. This proves the assertion
without identifying the two variables $z$ and $X$.

Let $m$ be the least $n$ with $P_n\ne0$. Upon setting $X=\e^{-1/z}$
and evaluating the odd variables at their actual values $\Y(z)$,
we obtain, for some $C>0$,
\begin{equation}\label{eq:fourierremainder}
 \e^{m/z}P^*(z)=P_m(z,\Y(z))+O(z^{-C}\e^{-1/z}).
\end{equation}
In fact \eqref{eq:coeffs} involves only finitely many products of
convergent Fourier series. Each product has a Taylor remainder
$O(X^{m+1})$ through degree $m$. The coefficients in $\K$ and the
odd variables grow at most as a power of $1/z$, by
Proposition~\ref{prop:mellin}. This proves \eqref{eq:fourierremainder}
even when the first several coefficients vanish by cancellation.

Apply Proposition~\ref{prop:odd} to $P_m$. Its leading term survives
the error in \eqref{eq:fourierremainder}, proving \eqref{eq:leading}.
For uniqueness, two different exponential orders have a ratio that
dominates or decays faster than every power of $z$. At equal
exponential order, two different powers of $z$ are separated in the
same way by comparison with powers of $|\log z|$. Finally the
difference of two admissible polynomials $A$ would tend to zero
as $\log z\to-\infty$, so it is identically zero.
\end{proof}

\subsection*{The ideals of prescribed order}

Put $m(0)=+\infty$ and let $m(P)$ denote the integer in
\eqref{eq:leading} for $P\ne0$. The next description gives a finite
test for each lower bound on this integer. We work in the coordinates
\eqref{eq:W}.

\begin{corollary}\label{cor:ideal}
Let $\psi$ be the compositional inverse at zero of $\Phi_4(X)$.
For $k=2,6$ let $R_{k,h}(T)$ be the Taylor polynomial of
$\Phi_k(\psi(T))$ of degree less than $h$. For every $h\ge1$,
the polynomials in $\K[\Y,W_2,W_4,W_6]$ satisfying $m(P)\ge h$
form the ideal
\begin{equation}\label{eq:ideal}
 \bigl(W_4^h,\ W_2-R_{2,h}(W_4),\ W_6-R_{6,h}(W_4)\bigr).
\end{equation}
\end{corollary}

\begin{proof}
The coefficient of $X$ in $\Phi_4$ is $240$, so $\psi$ exists.
The proof of Theorem~\ref{thm:order} identifies $m(P)$ with the
$X$-order in \eqref{eq:coeffs}. Modulo $X^h$, changing the parameter
to $T=\Phi_4(\omega X)$ with inverse $X=\omega^{-1}\psi(T)$ identifies the target with $\K[\Y][T]/(T^h)$.
The substitution sends $W_4$ to $T$ and the other two variables
to the indicated Taylor polynomials. Reducing first in $W_2,W_6$
and then modulo $W_4^h$ gives the kernel \eqref{eq:ideal}.
\end{proof}

Thus modulo the ideal every polynomial has a unique representative
$\sum_{r<h}B_r(\Y)W_4^r$, $B_r\in\K[\Y]$. If the representative is nonzero, the least $r$ with $B_r\ne0$ equals $m(P)$, since the leading
coefficient of $\Phi_4(\omega X)$ is $240\omega$.

For $h=1$ this is exactly the ideal of flat polynomials, generated
by $W_2,W_4,W_6$. Higher orders record cancellations between their
Fourier coefficients. For example, take $a=0,c=1$. Then $10W_2+W_4$ has order two,
since its linear coefficient is zero and its quadratic coefficient
is $10(-72)+2160=1440$. This linear polynomial belongs to the
ideal for $h=2$, although it lies outside the square of the ideal
for $h=1$. One further cancellation gives
\[
 10W_2+W_4-W_4^2/40=-20160 X^3+O(X^4).
\]
An example including an odd index is
\[
 (10W_2+W_4)Z_1(\e^{-4\pi^2 z})
 =\e^{-2/z}z^{-1}\left(
 \frac{360}{\pi^2}\bigl(\gamma-\log(4\pi^2z)\bigr)+O(z)\right)
\]
when the $W_k$ are evaluated as in \eqref{eq:W}.

\subsection*{From roots of unity to the whole circle}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At each root of unity Theorem~\ref{thm:order} excludes a polynomial
identity, since the leading term is nonzero for all sufficiently
small positive $z$. For any $|\alpha|=1$ a purported relation over
$\K_\alpha$ has representatives on a small disc about $\alpha$.
Clear poles there. A nonzero coefficient remains a nonzero germ at
every point of the disc by the identity theorem, even if its value
vanishes. The inner intersection is connected, and the disc
contains a root of unity. Restriction to that root gives a
contradiction. This transfers independence without asserting a
radial expansion at irrational angles.
\end{proof}

\begin{corollary}\label{cor:natural}
Every rational expression over $\C(q)$ in finitely many variables
of \eqref{eq:family} that does not belong to $\C(q)$ has the unit
circle as a natural boundary for meromorphic continuation.
\end{corollary}
\begin{proof}
Write the expression as $A/B$ with $B\ne0$. Its evaluated
denominator is not identically zero, by Theorem~\ref{thm:main}.
A continuation across $\alpha$ would give a germ $M\in\K_\alpha$
with $A-MB$ zero on evaluation. By independence this polynomial
is zero coefficient by coefficient. Taking any nonzero coefficient
of $B$ yields $M\in\C(q)$ as a germ, hence $A/B\in\C(q)$.
\end{proof}

\section{Two normalizations and their consequences}\label{sec:applications}

\begin{corollary}[Zudilin's functional problem]\label{cor:zud}
The functions $Z_2,Z_4,Z_6$ and $Z_{2a+1}$ for all $a\ge0$
are algebraically independent over $\C(q)$.
\end{corollary}

\begin{proof}
The inclusion $\C(q)\hookrightarrow\K_1$ is injective. A rational
function identity on the disc restricts to an identity in the
sense of Theorem~\ref{thm:main}, which applies with $j=0$.
\end{proof}

This is the function statement of \cite[Problem~2]{zudilin}.
Specialization at a fixed algebraic value of $q$ is a separate
Diophantine question.

For Okounkov's normalization \cite[\S\S1.2 and 3.3]{okounkov}, put
\[
 O_k(q)=\sum_{b\ge1}\frac{q^{kb}(1+q^b)}{(1-q^b)^{2k+1}},
 \qquad k\ge1 .
\]
In his notation $O_k=Z(2k+1)$. For example,
$O_1=Z_3$ and $O_2=(Z_5-Z_3)/12$ in the notation of \eqref{eq:z}.

\begin{corollary}[Free generation]\label{cor:ok}
All $D^j O_k$ for $k\ge1$ and $j\ge0$ are algebraically independent
over $\K_\alpha$ at every $|\alpha|=1$. In particular the substitution
\[
 \Q[T_{k,j}:k\ge1,\ j\ge0]\longrightarrow\Q[[q]],\qquad
 T_{k,j}\longmapsto D^j O_k
\]
is injective and has image the algebra $\mathrm{oqZ}$ of
\cite[\S3.3, (8)]{okounkov}.
\end{corollary}

\begin{proof}
For every $m\ge1$ the binomial expansion gives
\begin{align*}
 [u^m]\frac{u^k(1+u)}{(1-u)^{2k+1}}
 &=\binom{m+k}{2k}+\binom{m+k-1}{2k}\\
 &=\frac{2m^2}{(2k)!}\prod_{a=1}^{k-1}(m^2-a^2).
\end{align*}
For $m<k$ both sides vanish, and at $m=k$ they are one. For larger
$m$ factor the common consecutive factors from the two binomial
coefficients. Summing at $u=q^b$ over $b\ge1$ expresses $O_k$
in terms of $Z_3,Z_5,\ldots,Z_{2k+1}$, with coefficient $2/(2k)!$
on the last term. This triangular constant matrix is invertible at
each finite cutoff, and the same change applies after $D^j$.
Theorem~\ref{thm:main} proves the first assertion. Any formal
polynomial relation over $\Q$ at $q=0$ would be an analytic identity
on the disc by convergence. This proves injectivity, and the image
is the defining algebra.
\end{proof}

The weights and depths assigned in \cite[(9)]{okounkov} therefore
give a bigrading with Hilbert series
\[
 \sum_{w,d\ge0}\dim_{\Q}(\mathrm{oqZ}_{w,d})\,t^w u^d
 =\prod_{k\ge1}\prod_{j\ge0}(1-u t^{2k+1+j})^{-1}.
\]
Indeed each generator has weight $2k+1+j$ and depth one, and only
finitely many contribute below any fixed weight. The geometric
membership conjecture in \cite[\S3.4]{okounkov} concerns which series
belong to these spaces and requires additional input.

\section*{Checks and formalization}
The scripts \texttt{anc/check.py} and \texttt{anc/check\_cusps.py}
reproduce finite coefficient, rank and cancellation calculations.
The second script checks the finite Fourier sum for all reduced
fractions of denominator at most sixteen, using exact cyclotomic
arithmetic. Both outputs accompany the scripts.

The separate Lean sources in \texttt{anc/lean-supplement/} concern
the odd formal series and the Okounkov family, taken separately,
including independence with the variable $q$ over the complex
constants. Clearing denominators gives the corresponding statements
over $\C(q)$. The supplied logs cover two top-level modules.
The local mixed theorem, the radial orders and the natural
boundary are proved in the text and lie outside this formalization.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on recovering arithmetic information from complex functions in the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included extending the analysis from q = 1 to rational angles, tracking the phases in the residue matrix and deriving the natural boundary for rational expressions. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{99}

\bibitem{bezivin}
J.-P.~B\'ezivin,
\emph{Ind\'ependance lin\'eaire et alg\'ebrique de fonctions li\'ees
\`a la fonction $q$-dzeta},
Ann. Fac. Sci. Toulouse Math. (6) \textbf{17} (2008), 23--36.
\href{https://doi.org/10.5802/afst.1173}{doi:10.5802/afst.1173}.

\bibitem{dk}
D.~Dorigoni and A.~Kleinschmidt,
\emph{Resurgent expansion of Lambert series and iterated Eisenstein integrals},
Commun. Number Theory Phys. \textbf{15} (2021), 1--57.
\href{https://arxiv.org/abs/2001.11035}{arXiv:2001.11035}.

\bibitem{hao}
R.~Hao, \emph{Joint differential independence and natural boundaries
for dilates of higher divisor series},
\href{https://hexagonmath.org/abs/2612.11060v2}{Hexagon 2612.11060v2} (2026).

\bibitem{helminen}
J.~Helminen, \emph{Arithmetic independence of actions and differential
transcendence: The Stokes rank bound, marked resurgent variations,
and cross-family unification},
\href{https://hexagonmath.org/abs/2612.06783v4}{Hexagon 2612.06783v4} (2026).

\bibitem{dlmf}
F.~W.~J.~Olver et al., eds.,
\emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/24.8}{\S24.8},
\href{https://dlmf.nist.gov/25.11}{\S25.11},
\href{https://dlmf.nist.gov/5.11}{\S5.11},
\href{https://dlmf.nist.gov/25.4}{\S25.4} and
\href{https://dlmf.nist.gov/25.6}{\S25.6}.

\bibitem{okounkov}
A.~Okounkov, \emph{Hilbert schemes and multiple $q$-zeta values},
\href{https://arxiv.org/abs/1404.3873}{arXiv:1404.3873} (2014).

\bibitem{pupyrev}
Yu.~A.~Pupyrev, \emph{Linear and algebraic independence of
$q$-zeta values}, Math. Notes \textbf{78} (2005), 563--568.
\href{https://doi.org/10.1007/s11006-005-0155-3}{doi:10.1007/s11006-005-0155-3}.

\bibitem{xing}
Y.~Xing, \emph{Odd $q$-zeta values in degree-zero Donaldson--Thomas
theory of local surfaces},
\href{https://hexagonmath.org/abs/2612.04786v1}{Hexagon 2612.04786v1} (2026).

\bibitem{zagier}
D.~Zagier, \emph{Elliptic modular forms and their applications},
in \emph{The 1-2-3 of Modular Forms}, Universitext, Springer,
Berlin, 2008, 1--103.

\bibitem{zudilin}
W.~Zudilin, \emph{Diophantine problems for $q$-zeta values},
\href{https://arxiv.org/abs/math/0206179}{arXiv:math/0206179} (2002).

\end{thebibliography}
\end{document}